\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={The random-order ratio of Dual Next-Fit for bin covering is below two thirds},pdfauthor={Joshua Wicoff},pdfsubject={A counterexample to the conjecture of Fischer and Roglin}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}The random-order ratio of Dual Next-Fit\\[3pt]for bin covering is below two thirds\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}We disprove the conjecture of Fischer and R\"oglin that the asymptotic random-order ratio of Dual Next-Fit for bin covering is \(2/3\). A multiset of 2,500 rational items splits into 300 groups of sum one. On uniformly permuted repetitions of this multiset, the expected fraction of the optimum covered by Dual Next-Fit converges to a value strictly below \(100/151\). The construction splits the complement at the smallest scale into twenty fragments. A coupling with independent draws gives an explicit finite bound as well.\par\endgroup

\sect{1}{Bin covering in random order}
An item has size in \((0,1]\). A bin is covered once it has load at least one. We maximize the number of disjoint covered bins. Dual Next-Fit (DNF) puts items into one bin until it is covered, then starts a new bin. Excess load in a completed bin cannot be reused.

For a multiset \(I\) let \(\OPT(I)\) be the offline maximum. The adversary fixes \(I\), then a uniform random permutation \(\pi\) determines the arrival order. In the covering convention of [2, \S1.1], the asymptotic random-order ratio is
\[
 \mathrm{RR}(\mathrm{DNF})
 =\liminf_{\OPT(I)\to\infty}
 \frac{\E_\pi\,\mathrm{DNF}(\pi I)}{\OPT(I)} .
\]
Fischer and R\"oglin [2, Theorem 1 and \S5] prove a lower bound of \(0.501\) and conjecture equality with the upper bound \(2/3\). We give a negative answer.

\lead{Theorem}There is a fixed multiset \(H\) such that for \(r\) copies \(H_r\) of \(H\) we have \(\OPT(H_r)=300r\) and
\[
 \lim_{r\to\infty}\frac{\E_\pi\,\mathrm{DNF}(\pi H_r)}{300r}
 <\frac{100}{151}=\frac23-\frac{2}{453}.
\]
For every integer \(r\ge 2500^2\) the fraction on the left before taking the limit is less than \(2/3-1/453\). In particular \(\mathrm{RR}(\mathrm{DNF})<100/151\).

The exact ratio remains open in this argument. We use the separated complementary sizes of [1, Theorem 15] and modify the last scale. At that scale, a single large item needs twenty small fragments for an exact cover. A prefix with that large item and up to nineteen fragments still falls short. These extra unfinished prefixes push the expected load of the first completed bin past \(3/2\) in an auxiliary independent model. We transfer the estimate to permutations with exactly prescribed counts.

\sect{2}{An exact cover and its first bin}
Write \(d_j=1000^{-j}\). Build \(H\) from the following unit groups.
\[
\begin{array}{lll}
\toprule
 \text{Groups}&\text{Large item}&\text{Other items in the group}\\
\midrule
 1\ \text{per }j=1,\ldots,200 &1-d_j &\text{one of size }d_j\\
 100 &1-d_{201} &\text{twenty of size }d_{201}/20\\
\bottomrule
\end{array}
\]
There are 300 large items, 200 ordinary small items and 2,000 fragments. The sum and the displayed cover give \(\OPT(H_r)=300r\).

Label all 2,500 positions separately, including equal sizes. Draw labels independently and uniformly with replacement. Let \(T\) be the number of draws up to and including the first closure. The mean item size is \(\mu=300/2500=3/25\). Two large items suffice for closure, so \(\E T\) is finite. Since the event that draw \(i\) is needed depends only on earlier draws, the expected load at closure is
\[
 \mu\,\E T=\mu\sum_{k\ge0}\Prob(T>k).
\]
We lower bound this sum using three disjoint classes of prefixes at each length \(k\). Each has total size strictly below one.

\lead{No large item}For \(0\le k\le999\), even \(k\) copies of the largest small item have load at most \(999/1000\). The contribution over this range is
\[
 \mu\sum_{k=0}^{999}(22/25)^k=1-(22/25)^{1000}.
\]

\lead{One ordinary large item}For \(1\le k\le999\) require one large item of type \(j\le200\) and all other items of size strictly less than \(d_j\). Each such other item is at most \(d_j/1000\), and there are at most 998 of them. Excluding the 300 large labels and the first \(j\) ordinary small labels leaves a fraction \(x_j=1-(300+j)/2500\) of the labels available for those positions. The probability at this \(j\) is \(k x_j^{k-1}/2500\).

Differentiating a finite geometric sum gives
\[
 \sum_{k=1}^K kx^{k-1}=\frac{1-x^K(1+K(1-x))}{(1-x)^2}.
\]
At \(K=999\) and \(0\le x\le22/25\), the fraction lost from the infinite sum is at most \(1000(22/25)^{999}<1/10000\), since \((25/22)^8\ge 1+24/22>2\) and \(2^{24}>10^7\). The no-large contribution loses less than the same fraction from one.

Before multiplying by the truncation factor, the ordinary contribution is
\[
 \frac{\mu}{2500}\sum_{j=1}^{200}\frac{1}{(1-x_j)^2}
 =\frac1{300}\sum_{j=1}^{200}\left(1+\frac j{300}\right)^{-2}
 \ge \frac25-\frac{16}{7500}.
\]
Indeed, \((1+x)^{-2}\) decreases and integrates to \(2/5\) on \([0,2/3]\). The left and right sums for mesh \(1/300\) differ by \((1-9/25)/300\). We credit only the truncated right sum.

\lead{One terminal large item}For \(1\le k\le20\) require one of the 100 large labels of the last type and otherwise only fragments. There are at most nineteen fragments, so this prefix does not close a bin. Its probability is \((k/25)(4/5)^{k-1}\). It contributes
\[
 \frac{3}{625}\sum_{k=1}^{20} k(4/5)^{k-1}
 =\frac3{25}\left(1-5(4/5)^{20}\right)>\frac{141}{1250},
\]
where \((4/5)^{10}<109/1000\) and \((109/1000)^2<3/250\).

Together these three estimates give
\[
 \mu\,\E T>
 \frac{9999}{10000}\left(1+\frac25-\frac{16}{7500}\right)
 +\frac{141}{1250}>\frac{151}{100}. \tag{1}
\]
Without truncation the expression with factor one exceeds \(151/100\) by \(1/1500\). The deduction is less than \(14/100000\).

\sect{3}{From independent draws to uniform permutations}
Let \(D_n\) count the completed bins in the first \(n\) draws of an infinite independent sequence. Successive full bin lengths are independent copies of \(T\), since each closure leaves a fresh independent suffix. The sum of the lengths through bin \(D_n+1\) has expectation \((\E D_n+1)\E T\). To see this, reaching term \(i\) depends only on the first \(i-1\) lengths, and there are at most \(n+1\) terms. The sum exceeds \(n\), but the expected excess is at most \(\E T\). Conditional on the first \(n\) items, completing the current bin from its present load takes no longer than starting empty on the same future items. Therefore
\[
 \frac{n}{\E T}-1<\E D_n\le\frac{n}{\E T}. \tag{2}
\]

\lead{Changing the counts}Take \(n=2500r\), and let \(N_a\) count label \(a\) in the independent word. For each surplus label choose \(N_a-r\) of its occurrences uniformly for replacement, independently across surplus labels. Fill all selected positions with a uniformly shuffled list of the deficits. The resulting law is invariant under permutations of positions and each label occurs exactly \(r\) times. By transitivity it is uniform on such words. This is also the law obtained by permuting \(H_r\) and forgetting the copy indices.

The number \(M\) of replacements satisfies
\[
 \E M=\frac12\sum_a \E|N_a-r|\le1250\sqrt r,
\]
by Cauchy--Schwarz, since each \(N_a\) has mean \(r\) and variance \(r(1-1/2500)\).

\lead{Cost of an edit}On any word DNF equals the maximum number of disjoint consecutive intervals of sum at least one. Its own blocks give one inequality. For the other, order any such intervals from left to right. Inductively, the \(j\)-th greedy completion occurs no later than the end of interval \(j\), since the preceding completion leaves the whole interval available and sizes are nonnegative. One edit can spoil at most one witnessing interval. Reversing the edit gives an absolute change of at most one.

Writing \(C_r=\mathrm{DNF}(\pi H_r)\), the coupling gives
\[
 |\E C_r-\E D_n|\le1250\sqrt r .
\]
Since \(300r=\mu n\), (1) and (2) imply
\[
 \lim_{r\to\infty}\frac{\E C_r}{300r}
   =\frac1{\mu\,\E T}<\frac{100}{151}.
\]
Also \(\E C_r/(300r)<100/151+25/(6\sqrt r)\), with the last term at most \(1/600<1/453\) when \(r\ge2500^2\). As \(\OPT(H_r)\) tends to infinity, this proves the theorem. \fin

\sect{4}{A consequence for independent inputs}
The same example distinguishes two notions of a unit group in [1]. We refer specifically to arXiv:1512.04719v1. In its notation the class \(\mathcal P_{\rm two}\) allows a representation in which each unit configuration has at most two nonzero coordinates. The coordinates are multiplicities of distinct sizes. In particular a group of twenty-one items can qualify.

Let \(F\) be the size law of a uniform label of \(H\). Its rational probability vector is the sum of the 200 ordinary configuration vectors and 100 copies of the terminal configuration vector, divided by 2,500. The respective nonzero multiplicities are \((1,1)\) and \((1,20)\). Thus \(F\) belongs to the class defined on pp.~3--4 and 14 of [1].

For a length-\(n\) independent word write \(O_n\) for its offline optimum. A single edit changes this optimum by at most one, by discarding the group containing that position and then arguing in reverse. Hence \(|\E O_{2500r}-300r|\le1250\sqrt r\) by the same coupling. Adding fewer than 2,500 items changes the optimum by at most that many bins, so \(\E O_n/n\to\mu\) along all lengths. By (2) the ratio of expectations therefore satisfies
\[
 \lim_{n\to\infty}\frac{\E D_n}{\E O_n}
 =\frac1{\mu\,\E T}<\frac{100}{151}<\frac23.
\]
This contradicts the lower bound in [1, Theorem 24] for the class as defined there. The proof begins by reducing to a uniform list of complementary pairs. Such a list has mean \(1/2\), whereas \(F\) has mean \(3/25\). The example leaves the narrower statement for groups of two items untouched. No assertion about other versions is needed.

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\raggedright \refitem{1}C. Fischer and H. R\"oglin. \href{https://arxiv.org/abs/1512.04719v1}{Probabilistic Analysis of the Dual Next-Fit Algorithm for Bin Covering}. arXiv:1512.04719v1, 2015. See Definitions 1--4 and Theorems 15 and 24.
\refitem{2}C. Fischer and H. R\"oglin. \href{https://www.roeglin.org/publications/LATIN18.pdf}{Probabilistic Analysis of Online (Class-constrained) Bin Packing and Bin Covering}. LATIN 2018, \S\S1.1, 2 and 5.
\par\endgroup
\end{document}